\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.97in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,xcolor,hyperref}
\definecolor{ink}{HTML}{133347}\definecolor{green}{HTML}{066858}\definecolor{wash}{HTML}{E9F5F1}
\hypersetup{colorlinks=true,urlcolor=green,linkcolor=green,pdftitle={The asymptotic metric dimension of Johnson graphs on triples}}
\newcommand{\head}[2]{\clearpage\pdfbookmark[1]{#2}{p#1}{\color{green}\sffamily\small\bfseries #1\par}{\sffamily\color{ink}\LARGE\bfseries #2\par}\vspace{4pt}}
\newcommand{\sub}[1]{\par\vspace{5pt}{\sffamily\large\bfseries\color{green}#1\par}}
\newcommand{\key}[1]{\textbf{\color{ink}#1}}
\newcommand{\boxit}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\colorbox{wash}{\parbox{\dimexpr\linewidth-18pt\relax}{#1}}\endgroup\par}
\newcommand{\foot}[1]{\par\vfill{\small\color{ink}#1}}

\begin{document}
\thispagestyle{empty}\pdfbookmark[1]{The asymptotic metric dimension of Johnson graphs on triples}{title}
{\sffamily\color{green}\small\bfseries JOHNSON GRAPHS \quad / \quad RESEARCH NOTE \hfill 30 DECEMBER 2026}
\par{\color{green}\hrule}\vspace{10pt}
{\raggedright\sffamily\bfseries\color{ink}\huge The asymptotic metric dimension\\of Johnson graphs on triples\par}
{\small Jonathan Eiji Hollin \quad $\cdot$ \quad Independent researcher \quad $\cdot$ \quad AI-generated manuscript}

\key{Abstract.} Three of $n$ labels are marked. Each test names three labels and reports how many are marked. Choose all tests in advance. Let $f(n)$ be the fewest tests that always identify the marked triple. This is the metric dimension of $J(n,3)$, since the graph distance between triples $T$ and $H$ is $3-|T\cap H|$, the number of single replacements needed to go from one to the other.

\boxit{\key{Theorem.} Every resolving list of $m$ tests on $n\ge6$ labels satisfies
\[
                   8n\le13m+8.
\]
Consequently $\displaystyle\lim_{n\to\infty}f(n)/n=8/13$, as conjectured by Drera and Spiga [1].}

For $n=13q+r$, $0\le r<13$, [1, Theorem 1.3] gives $(36n-50)/59\le f(n)\le 8q+2r$. Combining that upper bound with the theorem and dividing by $n$ gives the limit. In fact \key{$f(13q)=8q$ for every integer $q\ge1$}, since $8q-8/13\le f(13q)\le8q$ and the cost is integral.

The proof builds on [1, \S\S3.2--3.3]. We count incidences in two layers separately, then combine the counts with different weights. Section 3 supplies a direct construction. The appendix describes the structure forced by near equality.

\sub{1. Turn labels into supports}
Write each label as the set of rows (tests) containing it. Add supports as integer indicator vectors, so a row appearing twice has entry two. By [1, Lemma 3.5], sums of any fixed number $k=1,2,3$ of distinct labels determine their summands. Indeed, an equality for $k<3$ extends to one for triples by adding the same $3-k$ labels outside both sets.

Thus supports are distinct. Let $z\le1$ count empty supports, and $s$ count singleton supports. Call supports of size $d\ge3$ heavy and put $E=\sum_{\rm heavy}(d-2)$. Comparing the $3m$ incidences with two per label gives
\[
                   2n=3m+s-E+2z. \tag{1}
\]
On the rows make a simple graph with the size-two supports as edges. Mark the $s$ rows carrying singletons. At most one edge joins two marked rows [1, (6)]. Given two such edges, add to each the singletons at the ends of the other. The sums agree even if the edges meet. If $z=1$, even one such edge plus the empty support equals its two singletons.

Unmark both ends of the possible internal edge. The remaining set $A$ is independent. Write $u=|A|$. We have $s+2z\le u+2$ in either case.
\foot{[1] A. Drera and P. Spiga, \emph{Some Remarks on the Orbit Dimension of Transitive Groups and on the Metric Dimension of Johnson Graphs}, Mediterr. J. Math. 23, 205 (2026). \href{https://doi.org/10.1007/s00009-026-03200-5}{doi:10.1007/s00009-026-03200-5}. Their $m,\ell$ correspond to our $n,m$.}
\head{02}{Counting the two layers}
Let $B$ consist of the rows outside $A$ with a neighbor in $A$. Write $v=|B|$, and let $a,b$ be the numbers of heavy incidences on $A,B$, respectively. The next two restrictions are the local path arguments of [1, (7), (14)], applied after unmarking.

\key{First layer.} No row can have two neighbors in $A$. Each incident edge plus the opposite singleton would give the same pair sum. Each row of $A$ uses one place for its singleton. Its two other places hold edge ends or heavy incidences. Each row in $B$ therefore receives exactly one edge from $A$, giving
\[
                   v=2u-a,\qquad v\le m-u. \tag{2}
\]
\key{Second layer.} Suppose $x$ outside $A$ has two neighbors $y,w$ in $B$. Let their respective neighbors in $A$ be $l,r$. If $l=r$, the four-cycle has equal sums on its two opposite edge pairs. Otherwise the path $l,y,x,w,r$ gives the collision
\[
           \{l,y\}+\{x,w\}+\{r\}=\{y,x\}+\{w,r\}+\{l\}.
\]
Hence each row outside $A$ receives at most one edge from $B$. Each row of $B$ has used one place on the edge to $A$ and carries no singleton. Indeed a singleton removed earlier cannot touch a retained singleton, by uniqueness of the internal edge. Counting both directions of an edge within $B$ gives
\[
                     2v-b\le m-u. \tag{3}
\]
\key{Heavy supports.} Let $P$ count triples contained in $A$ among the heavy supports. They are pairwise disjoint [1, (21)]. If two intersect, add to each the singletons of the other outside the intersection. This gives an equal sum of two or three labels per side. Thus $3P\le u$. Also
\[
                    a+b\le3E,\qquad a\le2E+P. \tag{4}
\]
Indeed $d\le3(d-2)$ for $d\ge3$ and $d\le2(d-2)$ for $d\ge4$. A triple contributes at most two to $a$ unless counted in $P$.

\boxit{\key{Combine before estimating.} Substitution in (2) and (3) gives $m\ge3u-a$ and $m\ge5u-2a-b$. Add the first inequality to twice the second. Since
\[
          5a+2b=3a+2(a+b)\le 3(2E+P)+6E\le12E+u,
\]
we obtain $3m\ge13u-5a-2b\ge12(u-E)$. Now (1) gives
$8n\le12m+4(u-E)+8\le13m+8$.}

\foot{This lower bound uses no computer search. For instance, at $n=1300$ the previous estimates allow 793 through 800 tests. The lower bound above forces 800, exactly the number in the construction.}
\head{03}{A direct construction for the upper bound}
We give an alternative check of the limiting upper bound and equality at multiples of 13. The construction uses the block idea in [1, Lemma 3.3]. We need only a limited form of separation between subsets of unequal sizes.

\sub{Two small blocks}
Each word in a line below specifies one label by listing the rows in which it occurs. We use hexadecimal digits $0,1,\ldots,9,\mathtt{a},\ldots,\mathtt{f}$ for row indices starting at zero. For instance, $\mathtt{06a}$ places that label in rows $0,6,10$. The first block is [1, Example 3.6] in this notation. Each line is a separate design.
\begin{center}\small
\begin{tabular}{ll}
13 labels & \texttt{12 06 5 3 237 17 47 2 6 14 0 456 035}\\[4pt]
26 labels & \texttt{0 1 2 3 4 5 6 7 8 9 a b 789 123 45b 06a 7e 4f 0d 8c 26d 5af 3be 19c de cf}
\end{tabular}
\end{center}
Each row occurs three times and every label occurs. Encode a support $D$ by $w(D)=\sum_{j\in D}4^j$. Adding up to three weights gives precisely the counts as base-four digits. For $k=1,2,3$, form $S_k$ by summing the weights of every $k$-subset of labels and discarding duplicate sums. Direct enumeration gives
\begin{center}
\begin{tabular}{rrrrrr}
\hline
Labels & Tests & $|S_1|$ & $|S_2|$ & $|S_3|$ & $|S_1\cap S_2|$\\\hline
13 & 8 & 13 & 78 & 286 & 1\\
26 & 16 & 26 & 325 & 2600 & 0\\\hline
\end{tabular}
\end{center}
Each of the first three set sizes equals the corresponding binomial coefficient. Thus once the local size is known, the local marks are determined.

\sub{Why independent blocks suffice}
Use $\lfloor q/2\rfloor$ disjoint 26-label blocks and, if $q$ is odd, one 13-label block. This uses $8q$ tests on $13q$ labels. Suppose two sets of the same size at most three give identical reports. Each occupied block is occupied on both sides. A difference in local sizes requires two blocks with opposite imbalances. Each such block must then contain two marks on one side and one on the other. At most one block, the optional 13-label block, permits this. That is a contradiction.

For $r>0$ and $q\ge1$ use the incidence construction of Bailey et al.\ [2, Corollary 11]. Choose three core labels that do not form a core test, and add the first extra label. Query all four triples on these four labels. The sum of the answers divided by three gives their total, and subtraction recovers each status. Query each further extra label with two of the known core labels. This determines the number of marks in the core and hence all marks, using $8q+r+3$ tests in total. This bounded remainder suffices for the limit.

\foot{The accompanying \texttt{blocks.py} reproduces the table. A singleton and a triple may give the same local report.\par
[2] R.~F. Bailey, J. C\'aceres, D. Garijo, A. Gonz\'alez, A. M\'arquez, K. Meagher and M.~L. Puertas, \emph{Resolving sets for Johnson and Kneser graphs}, European J. Combin. 34 (2013), 736--751. \href{https://arxiv.org/abs/1203.2660}{arXiv:1203.2660}.}
\head{A}{What near equality forces}
\key{Corollary.} Consider any sequence of resolving lists with $n\to\infty$ and $m/n\to8/13$. Up to $o(m)$ exceptional rows, three quarters of the rows carry a singleton, and the other quarter are their graph neighbors. Nearly all the latter are paired by edges within $B$.

More precisely, with the notation on pages 1--2,
\[
 \frac1m(u,v,E,P,a,b)\longrightarrow
 \left(\frac34,\frac14,\frac12,\frac14,\frac54,\frac14\right).
\]
All but $o(m)$ heavy incidences are in triples of type $AAA$ or $AAB$, where the letters give the row classes of the support. Each type occurs $m/4+o(m)$ times.

\sub{Proof from the unused margins}
Write the five nonnegative differences from (2)--(4) and the disjointness bound as
\[
\begin{aligned}
 F&=m-u-v,&G&=m-u-2v+b,\\
 H&=3E-a-b,&I&=2E+P-a,\qquad J=u-3P.
\end{aligned}
\]
Expanding with $v=2u-a$ gives the exact identity
\[
 F+2G+2H+3I+J
 =3m-12(u-E)=3(13m-8n)+12(s+2z-u).
\]
The right side is $o(m)$ since $0\le s+2z-u\le2$. Each difference is therefore $o(m)$. From $F,G,J$ we get $v=m-u+o(m)$, $b=v+o(m)$ and $P=u/3+o(m)$. Also $a=2u-v$. Hence $H$ gives $3E=2u+o(m)$ and $I$ gives $a=5u/3+o(m)$. Substituting back yields the six ratios.

A support of size $d\ge4$ contributes at least $2d-6\ge d/2$ to $H$. A triple meeting the complement of $A\cup B$ contributes at least one to $H$. A triple with at most one row in $A$ contributes at least one to $I$. Thus the exceptional heavy incidences total $o(m)$. The count of $AAA$ triples is $P$ and each $AAB$ triple accounts for one of the $b$ incidences.

Finally, every $B$ row has at most one neighbor in $B$. The $G$ unused destinations outside $A$ include every $B$ row with no such neighbor. Thus the induced graph on $B$ is a matching with at most $G=o(m)$ unmatched rows. \hfill$\square$

\sub{A consequence for optimal lists}
The same argument works with every $o(m)$ replaced by $O(1)$ when $m=8n/13+O(1)$. Indeed the weighted sum stays bounded and the preceding substitutions use only fixed coefficients. There are at most $3H+3I$ exceptional heavy incidences. Thus even an optimal list has only a bounded number of exceptions, by [1] and the theorem. In the 26-label block of Section 3, $(u,v,E,P,a,b)=(12,4,8,4,20,4)$ and all five differences vanish.
\foot{\textbf{Disclosure.} Jonathan Eiji Hollin directed the project. OpenAI Codex agents developed the arguments, wrote the text and code, and performed independent AI reviews. No human verification of the mathematics is claimed. Lean 4.12.0 checks the finite lower bound in the binary model and the limit conditional on an upper bound. The graph interpretation, construction and appendix are outside that verification.}
\end{document}